%% file: compatible-replacements.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{needspace}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Compatible local replacements for shifted lonely runners},
           pdfauthor={Chengyi Fang}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\T}{\mathbb{R}/\mathbb{Z}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\DeclareMathOperator{\lcm}{lcm}
\title{Compatible local replacements for shifted lonely runners}
\author{Chengyi Fang\\[-2pt]\small
\href{https://orcid.org/0009-0006-1237-7763}{ORCID 0009-0006-1237-7763}}
\date{27 November 2026}

\begin{document}
\maketitle
\begin{abstract}
Write \(1/(n+1+E_n)\) for the infimal covering radius of \(n\) shifted
runners with distinct positive integer speeds. Combining three rules of
Daria Poliakova and selecting compatible phases at shared speeds gives
\[
 E_n\ge\max\left\{\fl{n/125},\
          \fl{\frac{36071n-11671970}{4337929}}\right\}
 \quad(n\ge1),\qquad
 \liminf_{n\to\infty} E_n/n\ge\frac{577511}{69406489}.
\]
Sixteen exact recipes yield a recursive schedule.
One gives 476 distinct speeds at radius at most \(1/481\).
Lean verifies that configuration and the integer counting step for the
first bound. We also give a finite decision procedure for the local
affine class with arbitrary positive odd added speeds and real phase parameters.
\end{abstract}

\section{Covering radius and local replacements}

Let \(\norm{x}=\min_{k\in\Z}|x-k|\). For distinct positive integers
\(v_1,\ldots,v_n\) and phases \(s_i\in\T\), put
\[
 \gamma(v,s)=\max_{t\in\T}\min_{1\le i\le n}\norm{v_it+s_i},
 \qquad \Gamma(n)=\inf_{v,s}\gamma(v,s),
 \qquad E_n=\frac1{\Gamma(n)}-(n+1).
\]
A radius \(d\) covers the time circle when the intervals on which some
runner has distance at most \(d\) cover \(\T\). The stationary observer
is excluded from \(n\). A single runner covers a fraction \(2d\) of the
circle for \(0\le d\le 1/2\), so \(\Gamma(n)\ge 1/(2n)\).
Blanco, Criado and Santos proved \(\Gamma(n)<1/(n+1)\) for
\(5\le n\le17\) \cite[Theorem 1.8]{BCS}. Poliakova constructed
counterexamples for every \(n\ge95\) and proved \(E_n\ge\fl{n/287}\)
\cite[Theorems 1 and 2]{Poliakova}. Her strongest coefficient in
Table 1 is \(1/224\). The construction below improves the quantitative
bound by combining her rules across scales and accounting for overlaps.
Zhang's question about every \(n\ge5\) and the global minimizers
\cite[Question 8.5]{Zhang} also motivates exact computations at
individual sizes \cite{Upstream}.

Set \(\delta=1/(N+1)\). The zero-phase speeds \(2,4,\ldots,2N\) give
a \(\delta\)-cover. Of the \(N+1\) points \(0,2t,\ldots,2Nt\) modulo
one, two coincide or two successive points in circular order have
separation at most \(\delta\). Their index difference supplies a runner
covering \(t\). Call the smallest covering speed responsible for \(t\),
following Poliakova \cite[Definition 5]{Poliakova}.

A rule consists of a set \(R\) of deleted even speeds and a table \(P\)
of speeds \(v\) with prescribed phases \(a_v+h_v\delta\). The even entries
of \(P\) are rephased seed speeds and the odd entries are additions.
An even entry may be prescribed the identically zero phase.
The table has distinct speeds and \(R\cap P=\varnothing\), where a speed
in \(P\) means a speed in its domain. The affected even set is
\(Q=R\cup P_{\mathrm{even}}\), the support is \(Q\cup P\), and the gain
is \(|R|-|P_{\mathrm{odd}}|\).
At an odd scale \(b\), multiply each speed by \(b\) and retain its
phase formula. Such an application fits as soon as \(N\ge b\max Q/2\).

\begin{lemma}[Primitive-residue test]\label{lem:primitive}
For the rule to cover every time for which a speed it affects was
responsible in the even seed, for every \(N\) and admissible odd scale,
it is necessary and sufficient that the intervals
\[
 \left[\frac qv(-1-h_v),\,\frac qv(1-h_v)\right],
 \qquad v\in P,\quad vk/q+a_v\in\Z ,
 \tag{1}\label{eq:test}
\]
cover \([-1,1]\) for every \(q\in Q\) and \(0\le k<q\)
with \(\gcd(k,q/2)=1\).
\end{lemma}
\begin{proof}
If \(qb\) is responsible at \(t\), write \(qbt=k+\delta z\) with
\(k\in\Z\) and \(|z|\le1\). An integer divisor \(r>1\) common to \(k\)
and \(q/2\) would give a smaller even seed speed \(qb/r\) with distance
at most \(\delta/r\). Thus the residue of \(k\) modulo \(q\) is among
those tested. For each admissible \(v\) in \eqref{eq:test},
\(vbt+a_v+h_v\delta\) differs from an integer by
\(\delta((v/q)z+h_v)\). This proves sufficiency.

For necessity take \(b=1\) and fix any tested \(q,k\) and any
\(z\in[-1,1]\). At \(k/q\) each smaller even speed has positive distance
from the integers by the coprimality condition. At
\(t=(k+\delta z)/q\) they still have distance greater than \(\delta\)
for all sufficiently large \(N\), whereas \(q\) covers. Each replacement
with \(vk/q+a_v\notin\Z\) also has distance greater than \(\delta\)
there for sufficiently large \(N\).
For an aligned replacement and sufficiently small \(\delta\), the
distance is exactly \(\delta|(v/q)z+h_v|\).
Locality forces one aligned replacement's interval to contain \(z\).
\end{proof}

A collection of rules with disjoint supports composes. At each time,
an unaffected responsible speed still covers, and an affected one has a
witness of its own rule in the combined configuration.
There is also an overlapping composition. Take the union of all prescribed
speeds when each shared speed has the same affine phase (the constant term
is read modulo one). Remove only those speeds listed for deletion that
are absent from the prescriptions. Every affected speed was affected by
some member rule, and all witnesses of that rule survive. Hence its local
coverage survives. We count the gain after the union and the removal
of duplicates. A half-turn translation in time preserves the zero
phases of the even seed and adds \(1/2\) to the phase of each odd speed.
It preserves locality for the translated rule, since responsibility for
the seed is unchanged. This translation acts in the same way after
multiplication by any odd scale.

\section{Recipes with competing phase prescriptions}\label{sec:recipes}

Use rule \(A\) from Poliakova's Theorem 7 and rules \(B,C\) from the
\(19\to17\) and \(24\to21\) rows of her Table 1 \cite{Poliakova}.
For the exact data below, \([X]_{a,h}\) prescribes phase
\(a+h\delta\) at each speed in \(X\). All additions are odd.
\begin{align*}
 R_A={}&\{8,32,192\},\\
 P_A={}&[\{12,24,48,96\}]_{1/2,\,1/2}
       \cup[\{16,64\}]_{0,\,-1}\cup[\{3,9\}]_{1/4,\,0},\\[2pt]
 R_B={}&\{8,32,36,40,72,180,192,240\},\\
 P_B={}&[\{12,24,48,60,96,108,120\}]_{1/2,\,1/2}
       \cup[\{16,64,80\}]_{0,\,-1}\cup[\{216\}]_{0,\,-2}\\
     &{}\cup[\{3,9,27\}]_{1/4,\,1/4}
       \cup[\{15,45,135\}]_{3/4,\,1/4},\\[2pt]
 R_C={}&\{4,16,20,36,40,64,72,240,384,432\},\\
 P_C={}&[\{12,24,48,96,192\}]_{1/2,\,1/2}
       \cup[\{60,108,120,216\}]_{1/2,\,-1/2}\\
     &{}\cup[\{8,128\}]_{0,\,-1}\cup[\{80,144\}]_{0,\,1}
        \cup[\{32\}]_{0,\,-3/2}\\
     &{}\cup[\{3,45,81\}]_{1/4,\,-1/4}
        \cup[\{5,9\}]_{1/4,\,1/4}
        \cup[\{15,27\}]_{1/4,\,0}.
\end{align*}

A recipe starts with several odd dilations of these tables. Reflection
\(t\mapsto-t\) negates both phase coefficients. A translation by half a
turn changes the constant phase of an odd speed by \(1/2\) and leaves
the even seed in place. These operations specify the candidate
prescriptions at each speed. The recipe chooses at most one
prescription at any speed. It removes a specified subset of the
proposed deletions and installs a prescription at every proposed
deletion it keeps. A speed can thus be deleted even if a different
table proposed a phase for it. At a shared odd speed it installs only
one runner.

After these choices we verify the combined recipe directly by the
local condition in Lemma~\ref{lem:primitive}. The verification is
necessary because choosing one of two competing prescriptions may
remove a witness used by a constituent rule. The affected even set is
the union of the actual deletions and all installed even
prescriptions. Every other even speed remains at phase zero.
The gain is the number of actual deletions minus the number of
installed odd speeds.

All affected \(q\) for the recipes below are divisible by four.
If \(\gcd(k,q/2)=1\), then \(k\) is odd and coprime to \(q\).
Every constant phase has denominator dividing four. An aligned
track must therefore satisfy \(q\mid 4v\). With this divisibility,
alignment depends only on \(k\bmod 4\), and the alignment condition is
\[
   (4vk+(4a_v)q)\equiv0\pmod{4q}.
\]
One can test \(k=1,3\) for each affected \(q\). The accompanying
independent replay enumerates all primitive numerators by this congruence,
forms the rational intervals in \eqref{eq:test}, and verifies that their
closed union covers \([-1,1]\). In both checks the witnesses are drawn
from the installed prescriptions. The affected sizes and their
certified gains are
\[
\begin{array}{c|rrrrrrrr}
 \text{Gain} &1&2&3&4&5&6&7&8\\ \hline
 \text{Seed size} &96&120&216&480&600&864&1080&2400\\[2pt]
 \text{Gain} &9&10&11&12&13&14&15&16\\ \hline
 \text{Seed size} &3000&4320&5400&5832&7776&12000&15000&21600 .
\end{array}
\]
The indicated sizes suffice for the specific recipes, and each recipe
also works for larger seed sizes. Appendix~\ref{app:recipes} gives
the choices of copies, deletions and phases.

At seed size \(480\), the recipe removes 11 even speeds, rephases
17 others and adds 7 odd speeds. For example, it keeps speed 240
at a nonzero constant phase. Speed 120 with label \((1/2,-1/2)\)
meets its old zero-phase obligation. For odd \(k\), \(k/2+1/2\)
is integral and \(\lvert z/2-1/2\rvert\le1\) on \([-1,1]\).
The recipe gives 476 distinct positive integer speeds at radius at
most \(1/481\). A direct rational sweep
over the time circle checks that same configuration independently of
the local residue calculation. The Lean theorem
\texttt{MathLab.ScaleRule.certificate476} checks the literal
configuration and proves the cover for every real time.

\section{Counting the savings}\label{sec:count}

A dilation of any recipe by \(c\ge1\) coprime to 30 preserves the
ratio in \eqref{eq:test}. At an affected scaled speed \(qc\), the
primitive numerator is still odd because \(q\) is divisible by four.
The two checked residues therefore give exactly the witnesses needed
under dilation. All unscaled affected speeds and odd additions are
supported on the primes \(2,3,5\). Removing these prime factors from
a scaled speed recovers \(c\). Thus recipes assigned to distinct
cores \(c\) have disjoint supports and compose simultaneously.

Let \(H\) be the first thirteen seed sizes in the displayed table and
let \(B=(12000,15000,21600)\) be the last three, counted with their
positions in the gain sequence. Multiplying any recipe by five frees
the speeds in \(A_1,A_9,A_{81}\), where \(A_s\) denotes rule \(A\)
at dilation \(s\). Those three copies are pairwise disjoint and prime
to five, have total gain three and fit by size 7776. In fact all
\(A_{9^i}\) have mutually disjoint supports. The only speed of \(A\)
divisible by nine is 9, and speed 1 is absent. Hence no speed in the
support of \(A\) is nine times another speed in that support, nor
can a larger power of nine give a collision.

Starting with each recipe in \(B\), repeated multiplication by five
and addition of the three copies gives three more units at each
successive row of thresholds \(5^j B\), \(j\ge0\).
Indeed the three copies fit by \(5t\) for \(t\in B\), and the last
threshold in \(B\) comes before the first one in \(5B\). Thus a
single core with relative seed size \(x\) can attain the count
\[
    g(x)=\#\{t\in H:t\le x\}
       +\sum_{j\ge0}\#\{t\in B:5^j t\le x\}.
\]
The recipes attaining different counts can be different. A core uses
one recipe for its current count.

Write \(C_m(y)=\#\{1\le c\le y:\gcd(c,m)=1\}\).
The resulting saving at global seed size \(N\) is at least
\[
 G(N)=\sum_{t\in H}C_{30}(N/t)+\sum_{t\in B}C_6(N/t).
 \tag{2}\label{eq:count}
\]
The second term absorbs the powers of five, since each integer
coprime to six is uniquely \(5^j c\) with \(c\) coprime to 30.
If \(G(n+h)\ge h\), the construction with \(N=n+h\) leaves
at most \(n\) runners. Padding by unused positive integer speeds
preserves the cover at radius \(1/(n+h+1)\). Therefore \(E_n\ge h\).

\begin{theorem}\label{thm:main}
For every \(n\ge1\),
\[
 E_n\ge
 \max\left\{\fl{n/125},\
           \fl{\frac{36071n-11671970}{4337929}}\right\}.
 \tag{3}\label{eq:finite}
\]
Moreover,
\[
       \liminf_{n\to\infty}\frac{E_n}{n}
       \ \ge\ \frac{577511}{69406489}.
 \tag{4}\label{eq:liminf}
\]
\end{theorem}

\begin{proof}
For \(1\le r<m\) coprime to \(m\), the progression \(t(r+jm)\),
\(j\ge0\), contributes
\(\lfloor(N+t(m-r))/(mt)\rfloor\) to \(C_m(N/t)\). The
first 1029 integers \(h\), starting at zero, satisfy
\(G(126h)\ge h\) by direct integer evaluation. Advancing \(h\)
by 1029 shifts the argument by \(126\cdot1029\). For each progression,
floor superadditivity gives an increment of at least
\(\lfloor126\cdot1029/(mt)\rfloor\). The sum is 1038, so
\(G(126h)\ge h\) for every \(h\). With \(h=\fl{n/125}\),
\(n+h\ge126h\). This proves the first finite bound.
The Lean theorem \texttt{MathLab.ScaleCounting.all\_sizes}
verifies this integer induction.

For the second finite bound, the periods \(mt\) of the progression
indicators divide their least common multiple \(P=87480000\).
Each period has gain 721420, hence slope \(p/q=36071/4374000\).
The maximal discrepancy
\[
      K=\max_{N\ge0}\{pN-qG(N)\}=16045969
\]
occurs at \(N=4239239\) where \(G(N)=34956\). It is enough
to check the integers immediately before the hits in the progressions
in one period, and both period endpoints. On each intervening interval
the discrepancy increases, and the discrepancy is periodic since
\(pP=q\cdot721420\). The exact replay merges the sorted
progressions and obtains the displayed maximum. For
\(h=\fl{(pn+q-1-K)/(q-p)}>0\), one has
\[
   qG(n+h)\ge p(n+h)-K\ge q(h-1)+1 .
\]
Integrality gives \(G(n+h)\ge h\). The zero-phase seed proves the
bound when \(h\le0\).

To obtain \eqref{eq:liminf}, improve the per-core construction.
For \(x<38880\) use the recipe giving \(g(x)\). For
\(x\ge38880\), use the improved construction at \(x/5\),
dilate it by five, and add every \(A_{9^i}\) that fits at \(x\).
The supports are disjoint by the preceding argument. For
\(x\ge38880=5\cdot7776\) the head \(H\) fits at both \(x\)
and \(x/5\), and all of the first triple \(B\) fits at \(x\).
Thus \(g(x)=3+g(x/5)\) in this range. The first three
\(A_{9^i}\) always fit there, and the next first fits at
\(96\cdot9^3=69984>38880\). It follows by induction along the
recursion that the improvement is one additional unit at each
threshold \(96\cdot9^i5^j\), \(i\ge3\), \(j\ge0\).
For every fixed finite subset of these thresholds the density of counted
cores at each one is \(4/15\). Taking increasingly many of them gives
a lower limit of at least
\[
 \alpha=\frac{36071}{4374000}
    +\frac4{15}\sum_{i\ge3,\ j\ge0}
       \frac{1}{96\cdot9^i5^j}
    =\frac{577511}{69984000}
\]
for the saving divided by \(N\).
For \(0<a<\alpha\), all sufficiently large seed sizes save at least
\(aN\). Taking \(h=\fl{an/(1-a)}\) and \(N=n+h\)
then gives \(h\le aN\). Letting \(a\) increase to \(\alpha\)
proves \eqref{eq:liminf}.
\end{proof}

For example, at \(n=100000\) the two terms of \eqref{eq:finite} give
\(800\) and \(828\), respectively. The second yields a covering radius
at most \(1/100829\). The comparison is with earlier constructive
bounds for the same quantity. Poliakova's Theorem 1 gives
\(E_n\ge\fl{n/287}\), the largest coefficient for a single rule in
her Table 1 is \(1/224\), and the first MathLab release obtained
\(\fl{n/150}\) and the coefficient \(513079/69470921\)
\cite{Poliakova,MathLabVOne}. Poliakova's separate construction already
gives \(E_n\ge1\) for \(n\ge95\). The new bounds concern the same
all-size extremal quantity, with no new size in the open interval
\(58\le n\le94\).

\section{A finite decision problem for affine local rules}\label{sec:finite}

Fix an even integer \(L\ge2\) and a target gain \(r\ge1\). Consider
exactly the class of Lemma~\ref{lem:primitive}, in which the affected
even speeds do not exceed \(L\), the added speeds are positive odd
integers, and each phase is affine in \(\delta\) with coefficients
independent of \(N\).
\texttt{aadrianvv} used SAT to test finite speed and phase menus
for this kind of local condition, and carried out fixed-size patch
searches on the even seed \cite{UpstreamSearch}.

\begin{proposition}\label{prop:np}
The existence of such a rule of gain at least \(r\) is decidable.
With \(L\) in unary and \(r\) given as an integer, the decision
problem belongs to NP.
\end{proposition}
\begin{proof}
Fix the affected set \(Q\) of any viable rule and let \(M=\lcm(Q)\).
The number of odd additions is at most \(L/2-r\).
Within each residue class modulo \(M\) compress the added speeds,
in order, to the smallest distinct positive members of that class.
Since \(M\) is even, these speeds are odd. Replacing \(v\) by \(v'\le v\),
keep \(a_v\) and replace the slope by \(h_vv'/v\).
Alignment for every tested \(q,k\) is unchanged, while the absolute
value of the error expression in (1) is multiplied by \(v'/v\).
Thus all obligations remain covered and all added speeds are at
most \((L/2-r)M\).

Discard unused additions and restore unused even prescriptions to
phase zero. The latter can only remove affected rows. Each remaining
constant phase appears in some alignment, so it has denominator
dividing the original \(M\) when normalized modulo one.
Write \(u_v=-h_v/v\). On each tested row with affected speed \(q\)
the eligible intervals in the coordinate \(z/q\) have centers \(u_v\)
and radii \(1/v\), and must cover \([-1/q,1/q]\).
Choose a simple intersecting chain of eligible intervals whose union
covers the target. Such a chain exists by restricting the interval
graph to intervals meeting the target and connecting one that contains
each endpoint. Every chain constraint is a difference inequality on
centers or on one center and the reference \(u_0=0\), with bound a sum
of signed terms from \(1/q,1/v\).
We can discard or restore any prescriptions unused by these chains.

Let \(D\) be the lcm of the original \(Q\) together with the remaining
prescribed speeds. Scale all centers by \(D\). The right-hand sides
are integers, so flooring every coordinate preserves every selected
inequality, since \(x_i\le x_j+c\) implies
\(\lfloor x_i\rfloor\le\lfloor x_j\rfloor+c\) for integral \(c\).
The reference stays zero. Each originally used center satisfies
\(|u_v|\le1/2+1/v\) because its chain interval meets a target segment.
The resulting certificate has \(u_v\in D^{-1}\Z\), with
\(|u_v|\le1/2+1/v+1/D\).

One can encode the certificate using the universal \(M\) equal to
\(\lcm(2,4,\ldots,L)\) and the corresponding larger grid.
By a product bound its bit length is \(O(L\log L)\).
There are at most \(L/2\) prescribed speeds, so
\(\log D=O(L^2\log L)\). The checker tests the gain and
distinctness and verifies at most \(\sum_{q\le L}q\) interval unions
with polynomial bit complexity. No chain choices need be stored.
\end{proof}

\paragraph{A complete search without scanning a phase grid.}
Include every even \(q\le L\) in the rows, including retained zero-phase
speeds. A row is indexed by \(r_0=k/q\) from
Lemma~\ref{lem:primitive} and has target \([-1/q,1/q]\).
Identical fractions can be merged by keeping the largest target
interval. A retained even speed with \(a_v=h_v=0\) covers each of its
own rows. Conversely any cover of these rows by at most \(L/2-r\)
runners gives a rule as in Lemma~\ref{lem:primitive}, with each unused
even speed deleted. Declare all kept even speeds through \(L\) to be
prescribed, including the ones with zero phase. The assigned
witnesses all lie in the finite cover.

Start each row at its left endpoint. Suppose some rows are unfinished,
and pick a row with the smallest covered frontier \(f\). In any
completion some unused eligible runner covers an interval immediately
to the right of \(f\) on this row, because the existing covered
segments outside the frontier are empty in this starting and updated
representation. A finite completion has a member covering an entire
right neighborhood of \(f\), with left endpoint at most \(f\).
Place this runner's left endpoint at \(f\), preserving its width
\(2/v\) and its alignment on the chosen row. The position requires
\(a_v=-vr_0\bmod1\) and \(h_v=-1-vf\). It loses only points strictly
to the left of \(f\), already covered on every unfinished row where
the runner was eligible. Eligibility on another row \(s_0\) is
equivalent to \(\operatorname{den}(s_0-r_0)\mid v\).
On eligible rows we advance the frontier to \(f+2/v\) if this is an
increase, capped at the right endpoint. These advances maintain
connected coverage from the original left endpoint since the leftmost
frontier was selected. On every unfinished row, all previously placed
intervals met its original or then-current covered segment whenever
they extended it, so they leave no covered points beyond its current
frontier. Branching on the unused eligible speeds gives soundness and
completeness by induction on the remaining runner budget.

Only finitely many speeds need be branched on. Put
\(M=\lcm(2,4,\ldots,L)\). Two odd speeds with the same
\(\gcd(v,M)\) allow precisely the same row incidences after alignment
at a common row, since each relevant denominator divides \(M\).
Within any class choose at most the first \(L/2-r\) positive speeds.
To see completeness, replace the speeds of a completion by the
smallest distinct speeds in that class, sorted in matching order.
Align each replacement at an original served row and retain its
interval's left endpoint. The interval grows and all incidences are
preserved. Even speeds are left unchanged.

The exact search \texttt{local\_pivot.py} finds no cover of these rows
with \(L/2-1\) runners for \(L=2,4,6,8,10,12\). At \(L=12\) it
uses 24 rows and 26 candidate speeds. Its pruning is also exact.
At any step a set of pairwise incompatible active rows requires as
many remaining runners as there are rows in the set. When just
one runner remains, it must align with every active row and its
right endpoint must reach the largest active target endpoint.
This excludes positive gain through \(L=12\) in the stated class.
The cutoff is a limit on local even speeds, independent of the
global number of runners.

\section*{Verification and attribution}

The recipe choices are finite certificates, not claims of optimality
over every possible mixture. The intervals in this proof are checked
by rational arithmetic. The discrepancy and the low-cutoff
exclusions use exact finite enumeration.
The Lean development verifies a generic local transfer result,
the 476-runner example and the integer all-size counting inequality
under the displayed progression data. The identification of
those progressions with a physically realizable schedule, the larger
discrepancy bound and the limiting-layer argument use the written proof
and exact arithmetic checkers.

Poliakova devised the three rules and their original application at
disjoint odd dilations. The first MathLab release combined copies
whose shared phases were already compatible \cite{MathLabVOne}. This
revision checks recipes that choose from competing phases, and uses
the resulting sixteen recipes to improve the finite and asymptotic
bounds. The finite decision theorem is retained from the first release.
The prior SAT experiments on bounded phase menus are credited to
\texttt{aadrianvv} \cite{UpstreamSearch}.

\enlargethispage{2\baselineskip}
Chengyi Fang initiated and directed the work. OpenAI Codex led proof
development, integration and verification. GPT-6.2 Sol subagents helped with
mathematical audits and publication. GPT-6.2 Astra supplied derivations and
independent review through the Responses API. AI systems wrote the proofs,
code and manuscript. Chengyi Fang has not independently checked the proofs.

The article is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The original accompanying software uses the MIT License.

\appendix
\section{Recipe certificates}\label{app:recipes}

Each copy is specified by its rule letter, odd dilation, reflection bit
and half-turn bit. The deletion list gives the speeds actually removed.
At a surviving speed with multiple distinct labels, the list records
the selected \((4a,4h)\). Otherwise the unique surviving label is
used. All other evens in the seed retain phase zero. These data suffice
to reconstruct every interval union in Section~\ref{sec:recipes}.
The primitive-center check is to require \(4v\) divisible by \(q\),
retain arcs satisfying \(4vk+(4a)q\equiv0\bmod 4q\), and sweep the
resulting closed intervals in increasing order of left endpoint.

\input{recipes.tex}

\end{document}

%% file: recipes.tex
\Needspace{7\baselineskip}
\noindent\textbf{Gain 1, seed size 96.}
\begin{scriptsize}
\begin{verbatim}
Copies: A(1,0,0)
Deleted: 8, 32, 192
Ties: none
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 2, seed size 120.}
\begin{scriptsize}
\begin{verbatim}
Copies: B(1,0,0)
Deleted: 8, 32, 36, 40, 72, 180, 192, 240
Ties: none
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 3, seed size 216.}
\begin{scriptsize}
\begin{verbatim}
Copies: C(1,0,0)
Deleted: 4, 16, 20, 36, 40, 64, 72, 240, 384, 432
Ties: none
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 4, seed size 480.}
\begin{scriptsize}
\begin{verbatim}
Copies: A(1,0,0), C(1,0,1), A(5,1,0)
Deleted: 4, 16, 20, 36, 40, 64, 72, 160, 384, 432, 960
Ties: 3:(3,-1), 9:(3,1), 45:(3,-1)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 5, seed size 600.}
\begin{scriptsize}
\begin{verbatim}
Copies: A(1,0,0), C(1,0,1), B(5,1,0)
Deleted: 4, 16, 20, 36, 40, 64, 72, 160, 180, 200, 360, 384, 432, 900, 960, 1200
Ties: 3:(3,-1), 9:(3,1), 15:(3,-1)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 6, seed size 864.}
\begin{scriptsize}
\begin{verbatim}
Copies: A(1,0,0), C(1,0,1), A(3,1,0), B(5,1,0), A(9,1,0)
Deleted: 4, 16, 20, 36, 40, 64, 72, 160, 180, 200, 288, 360, 384, 900, 960, 1200, 1728
Ties: 3:(3,-1), 9:(3,0), 15:(3,-1), 48:(2,2), 81:(3,-1), 144:(0,4), 192:(2,2)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 7, seed size 1080.}
\begin{scriptsize}
\begin{verbatim}
Copies: C(1,0,0), A(3,0,0), B(5,1,1), B(9,1,1), C(5,1,0)
Deleted: 4, 16, 20, 36, 64, 72, 80, 100, 180, 200, 288, 320, 324, 360, 384, 648, 900, 1200,
    1620, 1728, 1920, 2160
Ties: 9:(1,0), 15:(3,1), 27:(1,-1), 45:(3,-1), 48:(2,2), 75:(3,-1), 135:(3,-1), 144:(0,4),
    192:(2,2), 225:(3,-1), 300:(2,-2), 400:(0,4), 405:(3,-1), 540:(2,-2), 600:(2,-2),
    720:(0,4), 1080:(2,-2)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 8, seed size 2400.}
\begin{scriptsize}
\begin{verbatim}
Copies: A(1,0,0), C(1,0,1), A(3,1,0), B(5,1,0), A(9,1,0), C(5,0,0), B(15,0,1), C(9,0,1),
    A(25,1,0)
Deleted: 4, 16, 20, 36, 40, 64, 72, 100, 160, 200, 288, 324, 384, 540, 648, 800, 1920, 2160,
    2700, 2880, 3456, 3600, 3888, 4800
Ties: 3:(3,-1), 9:(3,0), 15:(3,-1), 27:(3,-1), 45:(3,-1), 48:(2,2), 60:(2,-2), 75:(1,-1),
    81:(3,-1), 108:(2,-2), 120:(2,-2), 135:(3,-1), 144:(0,4), 192:(2,2), 216:(2,-2),
    225:(1,-1), 240:(2,-2), 405:(3,-1), 432:(2,-2), 480:(2,-2), 675:(1,-1), 720:(2,2),
    864:(2,-2), 960:(2,2), 1080:(2,-2), 1200:(2,-2)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 9, seed size 3000.}
\begin{scriptsize}
\begin{verbatim}
Copies: C(1,0,0), A(3,0,0), B(5,1,1), B(9,1,0), C(5,0,1), C(9,0,0), B(25,1,0)
Deleted: 4, 16, 20, 36, 40, 64, 72, 100, 160, 180, 200, 288, 324, 360, 384, 648, 800, 900,
    1000, 1620, 1800, 1920, 2160, 3456, 3888, 4500, 4800, 6000
Ties: 9:(1,0), 15:(1,-1), 27:(1,-1), 45:(1,-1), 48:(2,2), 60:(2,-2), 75:(3,-1), 81:(1,-1),
    108:(2,-2), 120:(2,-2), 135:(1,-1), 144:(0,4), 192:(2,2), 216:(2,-2), 240:(2,-2),
    243:(1,0), 405:(1,-1), 432:(2,-2), 480:(2,-2), 864:(2,-2), 1080:(2,-2), 1944:(2,-2)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 10, seed size 4320.}
\begin{scriptsize}
\begin{verbatim}
Copies: C(1,0,0), A(3,0,0), B(5,1,1), B(9,1,0), C(5,0,1), C(9,0,0), B(25,1,0), A(45,1,0)
Deleted: 4, 16, 20, 36, 40, 64, 72, 100, 160, 180, 200, 288, 324, 360, 384, 648, 800, 900,
    1000, 1440, 1620, 1800, 1920, 3456, 3888, 4500, 4800, 6000, 8640
Ties: 9:(1,0), 15:(1,-1), 27:(1,-1), 45:(1,-1), 48:(2,2), 60:(2,-2), 75:(3,-1), 81:(1,-1),
    108:(2,-2), 120:(2,-2), 135:(1,-1), 144:(0,4), 192:(2,2), 216:(2,-2), 240:(2,-2),
    243:(1,0), 405:(1,-1), 432:(2,-2), 480:(2,-2), 864:(2,-2), 1080:(2,-2), 1944:(2,-2)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 11, seed size 5400.}
\begin{scriptsize}
\begin{verbatim}
Copies: C(1,0,0), A(3,0,0), B(5,1,1), B(9,1,0), C(5,0,1), C(9,0,0), B(25,1,0), B(45,1,1)
Deleted: 4, 16, 20, 36, 40, 64, 72, 100, 160, 180, 200, 288, 324, 360, 384, 648, 800, 900,
    1000, 1440, 1620, 1800, 1920, 3240, 3456, 3888, 4500, 4800, 6000, 8100, 8640, 10800
Ties: 9:(1,0), 15:(1,-1), 27:(1,-1), 45:(1,-1), 48:(2,2), 60:(2,-2), 75:(3,-1), 81:(1,-1),
    108:(2,-2), 120:(2,-2), 135:(1,-1), 144:(0,4), 192:(2,2), 216:(2,-2), 240:(2,-2),
    243:(1,0), 405:(1,-1), 432:(2,-2), 480:(2,-2), 864:(2,-2), 1080:(2,-2), 1944:(2,-2),
    5400:(2,-2)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 12, seed size 5832.}
\begin{scriptsize}
\begin{verbatim}
Copies: C(1,0,0), B(5,1,1), B(9,0,0), B(25,1,1), B(45,1,1), C(25,1,0), C(27,1,1)
Deleted: 4, 16, 20, 36, 40, 64, 72, 100, 160, 180, 288, 360, 384, 400, 500, 900, 960, 972,
    1000, 1440, 1600, 1620, 1728, 1800, 1944, 4500, 6000, 6480, 8100, 8640, 9600, 10368,
    10800, 11664
Ties: 15:(1,-1), 27:(1,0), 75:(3,-1), 81:(1,-1), 108:(2,2), 135:(1,-1), 144:(0,-4), 216:(2,2),
    225:(3,-1), 243:(1,-1), 375:(3,-1), 405:(1,-1), 540:(2,2), 675:(3,-1), 720:(0,-4),
    864:(2,2), 1080:(2,2), 1125:(3,-1), 1215:(1,-1), 1500:(2,-2), 2000:(0,4), 2025:(3,-1),
    2160:(2,-2), 2700:(2,-2), 3000:(2,-2), 3600:(0,4), 5400:(2,-2)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 13, seed size 7776.}
\begin{scriptsize}
\begin{verbatim}
Copies: C(1,0,0), B(5,1,1), B(9,1,0), B(25,1,1), B(45,1,1), C(25,1,0), A(81,1,1)
Deleted: 4, 16, 20, 36, 40, 64, 72, 100, 160, 180, 288, 324, 360, 384, 400, 500, 648, 900,
    960, 1000, 1440, 1600, 1620, 1728, 1800, 2592, 3240, 4500, 6000, 8100, 8640, 9600, 10800,
    15552
Ties: 15:(1,-1), 27:(1,0), 75:(3,-1), 81:(1,-1), 225:(3,-1), 243:(1,0), 375:(3,-1),
    675:(3,-1), 1080:(2,-2), 1125:(3,-1), 1500:(2,-2), 1944:(2,-2), 2000:(0,4), 2025:(3,-1),
    2700:(2,-2), 3000:(2,-2), 3600:(0,4), 5400:(2,-2)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 14, seed size 12000.}
\begin{scriptsize}
\begin{verbatim}
Copies: C(1,0,0), B(5,1,1), B(9,1,1), B(25,1,1), B(45,1,1), C(25,1,0), A(81,1,1), C(45,0,0),
    A(125,1,0)
Deleted: 4, 16, 20, 36, 40, 64, 72, 100, 160, 180, 288, 324, 360, 384, 400, 500, 648, 900,
    960, 1000, 1440, 1600, 1620, 1728, 1800, 2592, 3240, 4000, 4500, 8100, 9600, 10800, 15552,
    17280, 19440, 24000
Ties: 15:(1,-1), 27:(1,-1), 75:(3,-1), 135:(1,-1), 225:(3,-1), 243:(1,-1), 375:(3,-1),
    405:(1,-1), 540:(2,-2), 675:(3,-1), 1080:(2,-2), 1125:(3,-1), 1215:(1,-1), 1500:(2,-2),
    1944:(2,-2), 2000:(0,4), 2025:(3,-1), 2160:(2,-2), 2700:(2,-2), 3000:(2,-2), 3600:(0,4),
    4320:(2,-2), 5400:(2,-2), 9720:(2,-2)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 15, seed size 15000.}
\begin{scriptsize}
\begin{verbatim}
Copies: C(1,0,0), B(5,1,1), B(9,1,1), B(25,1,0), B(45,1,1), C(25,1,0), A(81,1,1), C(45,0,0),
    B(125,1,0)
Deleted: 4, 16, 20, 36, 40, 64, 72, 100, 160, 180, 288, 324, 360, 384, 400, 500, 648, 900,
    960, 1000, 1440, 1600, 1620, 1728, 1800, 2592, 3240, 4000, 4500, 5000, 8100, 9000, 9600,
    10800, 15552, 17280, 19440, 22500, 24000, 30000
Ties: 15:(1,-1), 27:(1,-1), 75:(3,-1), 135:(1,-1), 225:(3,-1), 243:(1,-1), 375:(3,-1),
    405:(1,-1), 540:(2,-2), 675:(3,-1), 1080:(2,-2), 1125:(3,-1), 1215:(1,-1), 1500:(2,-2),
    1944:(2,-2), 2000:(0,4), 2025:(3,-1), 2160:(2,-2), 2700:(2,-2), 3000:(2,-2), 3375:(3,-1),
    3600:(0,4), 4320:(2,-2), 5400:(2,-2), 9720:(2,-2)
\end{verbatim}
\end{scriptsize}

\Needspace{7\baselineskip}
\noindent\textbf{Gain 16, seed size 21600.}
\begin{scriptsize}
\begin{verbatim}
Copies: C(1,0,0), B(5,1,1), B(9,1,1), B(25,1,0), B(45,1,1), C(25,1,0), A(81,1,1), C(45,0,0),
    B(125,1,0), A(225,1,0)
Deleted: 4, 16, 20, 36, 40, 64, 72, 100, 160, 180, 288, 324, 360, 384, 400, 500, 648, 900,
    960, 1000, 1440, 1600, 1620, 1728, 1800, 2592, 3240, 4000, 4500, 5000, 7200, 8100, 9000,
    9600, 15552, 17280, 19440, 22500, 24000, 30000, 43200
Ties: 15:(1,-1), 27:(1,-1), 75:(3,-1), 135:(1,-1), 225:(3,-1), 243:(1,-1), 375:(3,-1),
    405:(1,-1), 540:(2,-2), 675:(3,-1), 1080:(2,-2), 1125:(3,-1), 1215:(1,-1), 1500:(2,-2),
    1944:(2,-2), 2000:(0,4), 2025:(3,-1), 2160:(2,-2), 2700:(2,-2), 3000:(2,-2), 3375:(3,-1),
    3600:(0,4), 4320:(2,-2), 5400:(2,-2), 9720:(2,-2)
\end{verbatim}
\end{scriptsize}